\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=27mm]{geometry}
\usepackage[expansion=false]{microtype}

\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={One root neighbour suffices for powers of balanced trees},pdfauthor={Bernardo Quintero},pdfsubject={Extremal graph theory},pdfkeywords={rooted trees, extremal numbers, Bukh-Conlon conjecture, bipartite graphs}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\ex}{ex}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\title{\bfseries One root neighbour suffices\\for powers of balanced trees}
\author{Bernardo Quintero}
\date{26 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Take several copies of a tree and identify corresponding vertices of a
fixed independent set of roots. Liu and Dai proved the upper bound
conjectured by Bukh and Conlon for balanced trees in which every
non-root has at least two root neighbours. We prove that one suffices. For density
$\rho$ the upper bound is $O(n^{2-1/\rho})$ for each fixed number of copies.
The argument also determines the extremal exponent for sufficiently
large powers of unbalanced trees under the same local hypothesis.
We sample the tree by a random walk and bound how much the root images
in a branch reveal about the walk just outside it. At a vertex with
several branches, we compare two walks that give the same observations.
\end{abstract}
\begin{quote}\small
\end{quote}

\section{The one-neighbour question}\label{sec:intro}

How many edges force several copies of a tree to agree on a set of
roots and be disjoint everywhere else? For balanced trees Liu and
Dai~\cite[Theorem~1.3]{LD} obtained the conjectured upper bound when
each non-root has at least two root neighbours. They asked whether
one suffices~\cite[Question~7.1]{LD}.

All graphs are finite and simple. Copies need not be induced.
Write $\ex(n,F)$ for the maximum number of edges in an $n$-vertex graph
containing no copy of $F$. Let $T$ be a tree with a nonempty independent
set $R$ of roots and nonempty interior $I=V(T)\setminus R$. In the
\emph{power} $T_R^k$ we take $k$ copies of $T$, identifying corresponding
roots and making no other identifications. The integer $k\ge1$ is fixed.
In subscripts of asymptotic estimates, $T$ includes the choice of $R$.
The \emph{density} is $\rho=e(T)/|I|$. The pair $(T,R)$ is
\emph{balanced} if every $U\subseteq I$ meets at least $\rho|U|$ edges,
where an edge meets $U$ if it has an endpoint in $U$.

\begin{theorem}\label{thm:one}
Suppose that $(T,R)$ is balanced and each non-root has a root neighbour.
Then
\[
                      \ex(n,T_R^k)=O_{T,k}(n^{2-1/\rho}).
\]
The bound holds in bipartite hosts with either prescribed correspondence
of the two classes.
\end{theorem}

This answers the question of Liu and Dai, who take $R$ to be the set
of leaves. Their extension to independent roots appears in
\cite[Remark~6.4]{LD}. The prescribed assertion means that we may
specify which class of $T$ goes to which side of the host, using the
same choice for all copies.

Bukh and Conlon~\cite[Conjecture~3.1]{BC} conjectured this upper bound
for all balanced rooted trees. The case in which some non-roots have no
root neighbour remains open in general. The distinction between a
specified tree and the exponent alone matters here. The existence of
a graph realising each rational exponent in $(1,2)$ is known by work
of Conlon et al.~\cite[Theorem~1.2]{CJJ}. For small powers $k\le\rho$,
the ordinary upper bound already follows from the theorem of Grzesik,
Janzer and Nagy~\cite[Theorem~1.6]{GJN} on replacing each vertex of
a tree by $k$ clones, as observed in \cite[Section~7.1]{LD}.

\subsection{The densest part of the tree}

For $U\subseteq I$ let $e_U$ count the edges with both ends in $U$
and those from $U$ to $R$. Put
\[
                  \lambda_*=\max_{\varnothing\ne U\subseteq I}
                                           \frac{e_U}{|U|}.
\]
Taking complements shows that balance is equivalent to
$\lambda_*=\rho$. We will prove the following stronger upper bound.

\begin{theorem}\label{thm:max}
If each non-root has a root neighbour, then
\[
                     \ex(n,T_R^k)=O_{T,k}(n^{2-1/\lambda_*})
\]
with either prescribed correspondence in bipartite hosts.
\end{theorem}

\begin{corollary}\label{cor:sharp}
Under the same hypothesis,
$\ex(n,T_R^k)=\Theta_{T,k}(n^{2-1/\lambda_*})$ for all sufficiently large
fixed $k$. For integer $\lambda_*=q\ge2$ this holds for every $k>(q-1)!$.
\end{corollary}

\begin{proof}
The count $e_U$ is additive over the components of $T[U]$. We can
therefore take a connected maximiser $U$. A root has at most one
neighbour in $U$, since $T$ has no cycle. The tree on $U$ and its
adjacent roots is balanced at density $\lambda_*$ by maximality.
Its power is a subgraph of $T_R^k$. Apply the lower bound of Bukh and
Conlon~\cite[Lemma~1.2]{BC} if $\lambda_*>1$. Their excluded
family contains this power, so the same lower bound holds here.
At $\lambda_*=1$ a
matching gives the linear lower bound for $k\ge2$.

If $\lambda_*=q\ge2$ is an integer, the number of roots adjacent to $U$
is $(q-1)|U|+1$. Some vertex thus has at least $q$ root neighbours.
Its copies give a $K_{q,k}$, so the norm graphs of Alon, R\'onyai and
Szab\'o~\cite[Corollary~6]{ARS} give the stated range.
\end{proof}

For example, start with \emph{any} tree on $a$ vertices and attach one
root leaf at each vertex. On a connected set of $j$ vertices we have
$e_U=2j-1$. Thus the exponent for large powers is $2-a/(2a-1)$,
independently of the shape of the original tree.

Several special cases of the ordinary upper bound are known. For $a=2$
the power consists of $k$ internally disjoint paths of length three
with common endpoints, covered by the theta bound of Faudree and
Simonovits~\cite{FS}. For $a=3$ the star and the path coincide.
The corresponding comb was treated by Jiang, Ma and
Yepremyan~\cite{JMY}. Kang, Kim and Liu~\cite{KKL} treated stars
of arbitrary order and the comb with $a=4$. Conlon and
Janzer~\cite[Theorem~3.1]{CJ} also allow a single root leaf at the
centre of a star with $r$ arms and $s$ root leaves at each outer
position, for $r\ge s\ge1$.

The standard balanced trees $T_{a,b}$ of Bukh and Conlon have $a$
non-roots and $b$ edges~\cite[Definition~1.5 and Lemma~1.3]{BC}.
At $b=2a-1$ there is a root leaf at each non-root. For larger $b$
the recursive construction adds one at every non-root.
Thus for $a\ge2$ and $b\ge2a-1$ we get
\[
            \ex\bigl(n,(T_{a,b})_R^k\bigr)=O_{a,b,k}(n^{2-a/b}),
\]
with the matching order for all sufficiently large fixed $k$.
The two-neighbour argument in \cite[Section~5.4]{LD} applies from
$b=3a-1$ onwards. The single recursive step here already covers
every rational exponent in $[3/2,2)$ with these particular trees.

\subsection{What a branch tells us}

Start a stationary random walk on the interior tree and choose the
root images at its vertices. If, after seeing these root images, no
interior image can be predicted with appreciable probability, a greedy
argument packs as many disjoint interiors as we need. The difficulty
is that some parts of the walk may be predictable and others may not.

Consider a branch attached to a vertex $x$. If its root images reveal
its first step from $x$, we have learned one neighbour of the unknown
image of $x$. Several such revelations compete for the same information.
Our main estimate bounds the likelihood of the image at $x$ given all
the root images in the branch. This lets us use a prediction of the
first step even when the rest of the branch remains hidden.

We use the registration argument of Liu and Dai to find a vertex with
at least two revealed neighbours in Section~\ref{sec:setup}. The case
of density below two follows from this argument and a resampling
procedure in Appendix~\ref{app:low}. Section~\ref{sec:scores}
settles the range from two up to three. Section~\ref{sec:rank}
chooses how to sample the labels at higher densities. Section~\ref{sec:pair} compares two walks at a
branching vertex. Section~\ref{sec:induct} uses this comparison to
pass a likelihood bound from each branch to its parent.
Sections~\ref{sec:high} and~\ref{sec:three} finish the induction in
the two remaining ranges of densities.

\section{The tree walk and its boundary}\label{sec:setup}

\subsection{Reduction to a connected interior}

Fix a real $\lambda\ge1$. We prove the prescribed upper bound
$O_{T,k,\lambda}(n^{2-1/\lambda})$ whenever $\lambda_*\le\lambda$.
The ordinary bound follows by taking a bipartite subgraph retaining
at least half the edges. For each component of $T[I]$, take that
component and all its adjacent roots. In each piece the roots are
leaves. Its value of $\lambda_*$ is at most the original one.

The powers of the pieces can be joined one root at a time, since
contracting the components gives a tree. We recall the gluing argument
of Dong, Gao and Liu~\cite[Lemma~2.1]{DGL} in the prescribed form
of \cite[Lemma~6.2]{LD}. Suppose that powers already joined give a
graph $F_0$ and that the next piece power $F$ attaches at a named root.
Call a vertex $v$ on the designated host side bad if some set of at
most $|V(F_0)|$ other vertices meets every prescribed copy of $F$
with that root at $v$.

Given the bound for $F$, only $O(n^{2-1/\lambda})$ edges meet bad
vertices. Indeed, fix one blocking set at each bad vertex and mark all
vertices independently with probability $1/2$. On the designated side
keep only marked bad vertices with no marked blocker. On the opposite
side keep all marked vertices. The retained subgraph has no prescribed
$F$. Apart from $O(n)$ edges to blockers, each edge from a bad vertex
survives with probability bounded below. This proves the claim by
expectation. Delete the bad vertices, find $F_0$ by its bound and
extend it to $F_0\cup F$ in the original graph.

Henceforth $I$ is a tree, and we call its vertices \emph{positions}.
There are $r_z\ge1$ distinct root leaves at each $z\in I$.
Put $w_z=1+r_z-\lambda$ and $w(J)=\sum_{z\in J}w_z$. On a nonempty
connected $J$, we have $e_J=\lambda|J|+w(J)-1$. Our hypothesis becomes
\begin{equation}\label{eq:bal}
             w(J)\le1\qquad(\varnothing\ne J\subseteq I
                                  \text{ connected}).
\end{equation}
If $\lambda=1$, the only piece is a single edge and its power is a
star. Bounding degrees on the class of its centre gives the linear
bound. Take $\lambda>1$ and minimise $|I|$ among failures for this fixed
$\lambda$, allowing any fixed $k$ and either prescription. Every proper
connected restriction with its original root leaves satisfies
\eqref{eq:bal}. In any sequence of subgraphs still exceeding our bound
by a divergent factor, each such restriction therefore occurs to any
fixed power in the inherited classes for all sufficiently large indices.

\subsection{Sampling the positions}

Take a sequence of counterexamples with the ratio of the edge count to
the order raised to $2-1/\lambda$ tending to infinity. In each graph
choose a subgraph maximising this ratio. Write $N,L$ for its order and
size. The ratio still diverges, so $N\to\infty$. Fix a small constant $0<\eta<1/2$.
Take all vertices of degree above $2L/(\eta N)$, at most $\eta N$ vertices,
and $\lfloor\eta N\rfloor$ uniformly chosen others. Every edge meeting the
first set survives with probability at least $\eta/2$ for large $N$. The
number surviving is at most $(2\eta)^{2-1/\lambda}L$. Thus deleting the high
vertices loses at most $L/4$ edges for a sufficiently small fixed $\eta$.
Successively delete vertices of degree below $L/(4N)$ to obtain a graph $G$ of
order $n\asymp N$, at least $L/2$ edges, and degrees comparable to its average
$d$. In particular
\[
                 p=d/n,\qquad M=np^\lambda\longrightarrow\infty .
\]
The minimum degree of $G$ tends to infinity. Here $p=o(1)$ since at positive
density averaging stars gives a complete bipartite graph with both parts
arbitrarily large.

We write $\lesssim$ for inequalities up to fixed multiplicative constants.
Constants can depend on the fixed tree, the parameters and any fixed losses in
probability.

We will use a spanning subgraph $H$ with $\Theta(nd)$ edges and nonzero
degrees comparable to $d$. On each class separately let $\nu(v)=d_H(v)/e(H)$,
of order $1/n$ on the support. Let $P$ be the uniform neighbour transition in
$H$. Thus
$\nu(x)P(x,v)=\nu(v)P(v,x)$. A stationary walk on a tree starts with law $\nu$
on the appropriate class and takes independent steps to the children. We may
reroot it at any position. All probabilities below use the unrestricted walk
unless a restriction is specified. A restriction keeps a subprobability,
without renormalising.

Write $N_G(z)$ for a neighbourhood. We have
\begin{equation}\label{eq:escape}
             \sup_{x:\ d_H(x)>0,\ z\in G} P^2(x,N_G(z))=o(1).
\end{equation}
Indeed the two-step count is at most twice the number of edges between or
within two sets of order $O(d)$. Before pruning we maximised the ratio, so
this number is $O(L(d/N)^{2-1/\lambda})$. Dividing by $\Omega(d^2)$ gives
$O(p^{1-1/\lambda})=o(1)$. The estimate also holds for longer walks by
considering their last two steps.

All probabilities and experiments below are on this sequence. Passing to
subsequences is implicit. A positive event has probability bounded below by a
positive constant. Every tree, power and number of stages is fixed.

It follows that lists drawn at different positions from their own walk images
using independent randomness have no collisions except on $o(1)$ mass,
provided their entries are neighbours of the respective images in $G$ and each
list has distinct entries. Indeed, positions whose labels could coincide are
at even distance at least two. Given the first image and its label,
\eqref{eq:escape} makes adjacency of the other image to this label unlikely. A
different walk position hits a prescribed label with probability $O(1/d)$ by
the last step, and distinct positions of the walk collide with probability
$O(1/d)$.

Set $q=\lfloor\lambda\rfloor$. For a single position the assertion follows by
averaging over ordered lists of $r$ distinct neighbours. We have $r\le q$ by
\eqref{eq:bal}, and $\Omega(nd^r)$ stars give an average of $\Omega(np^r)$
centres per list in the prescribed class. This tends to infinity. Hence we may
take $|I|\ge 2$.

\subsection{Registration}

For $z\in I$ write $X_z$ for the walk image and call the images of
the root leaves at $z$ its \emph{labels}. We will sometimes draw the
labels on an entire connected set jointly. A useful feature of the
following lemma is that the labels need not be uniform or independent
within this set.

Consider a nonempty connected set $U\subseteq I$. Give it labels $f$, with arbitrary
joint law reading only its own interior walk and independent randomness. Each
label must be adjacent to the corresponding interior image. The walk and the
registers below use $H$, while the final embedding may use all edges of $G$.
Let the cut edges be $u_i y_i$ with $u_i\in U$. Given the interior walk of $U$
and $f$, the images of the $y_i$ are independent fresh steps from the
respective $u_i$. Write $t$ for these images. A realisation must be injective and respect all
prescribed classes and all edges, including the cut edges. A record $(f,t)$ is
rich if the labels and exterior images are distinct and $U$ admits an
increasing number of realisations in $G$ with those data fixed, with pairwise
disjoint interiors avoiding the data. We use this notion along sequences, with
a common lower bound tending to infinity.

\begin{lemma}[Registration]\label{lem:reg}
If rich records occur on a positive event with distinct interior
images, labels and exterior values, then some position of $U$ has
at least two neighbours in $I\setminus U$.
\end{lemma}

\begin{proof}
We extend the registration argument of Liu and Dai~\cite[Lemma~3.2]{LD} to
several cut edges. If $U$ is the entire tree, richness contradicts avoidance.
Otherwise write its cut edges as $u_i y_i$, with $u_i\in U$, and suppose all
$u_i$ are distinct. In each complementary component at $y_i$ use one of the
existing roots of $y_i$ as a reference.

Use a separate register per component. Register groups of $K$ copies of this
component in $H$ with common roots, prescribed classes and disjoint interiors.
Each group registers the $K$ edges from the reference image $x$ to the images
of $y_i$. Within a register each oriented edge identifies at most one group
and member. For each $x,z$ allow at most $\eta d$ registered edges from $x$ in
groups using $z$ as a nonreference root. Take a maximal system for small fixed
$\eta$ and large fixed $K$.

In each register only $o(nd)$ edges of $H$ remain unregistered. Indeed join
$x,z$ in a simple undirected graph on $V(H)$ when the count for some ordering
exceeds $\eta d-K$, which is at least $\eta d/2$ for large $d$.
Summing the counts gives $O_\eta(n)=o(nd)$ such pairs for fixed $\eta$. If $\Omega(nd)$ edges remained, remove vertices of conflict degree
above a sufficiently large constant, losing at most half these edges. Remove
the conflict edges themselves. A conflict-independent set still spans
$\Omega(nd)$ remaining edges. Mark vertices independently with probability
$1/2$ and keep marked vertices with no marked conflict neighbour. Each
candidate edge has both ends kept with probability bounded below. The
surviving subgraph exceeds the bound by a divergent factor since
$nd/n^{2-1/\lambda}=M^{1/\lambda}\to\infty$. Hence minimality of the target
provides a group that could still be added, a contradiction.

Given $X_U,f$, the $X_{y_i}$ are independent fresh steps in the unrestricted
experiment. Averaging over the inner data, each misses registration with
unconditional probability $o(1)$ by the stationary edge law. On distinct inner
data all reference images $X_{u_i}$ are distinct and avoid $f$. Expose the
groups successively, leaving the member indices unexposed. Nonreference roots
hitting $f$, any reference image or earlier root lists cost $O(\eta)$ by the
cap. Given inner data and groups the member indices are independently uniform.
The fixed vertices to avoid are the labels $f$, all reference images
$X_{u_j}$ and all nonreference roots of the chosen groups. For each group
at most one member interior contains a given vertex. Thus collisions
with this bounded list cost $O(1/K)$. So do collisions between member
interiors, by first fixing one member of each pair. We subtract all
these costs before restricting to rich records.

Let $\varepsilon_0>0$ be a lower bound for the success probability in
the lemma. For averaging, keep only the requirements of distinct
$X_U,f,t$ and richness of $(f,t)$. This event contains the success
event even if the latter reads other variables. Set
$\delta=\varepsilon_0/2$ and let $h$ count the cut edges.
Choose $\eta$ small, then $K>k h |I|/\delta$ sufficiently large,
and finally $n$ large. Clean successes have probability at least
$\delta$. Thus for some inner data and groups in the support, at least
$\delta K^h$ clean member tuples give rich records. A forbidden vertex
eliminates at most $hK^{h-1}$ tuples through their interiors. Choose
$k$ disjoint tuples. The supply of disjoint realisations for each
exceeds $|V(T_R^k)|$ for large $n$, so we can realise $U$ avoiding all
fixed roots, other interiors and earlier choices. The original values
$X_{u_i}$ now serve only as reference roots. The new realisations supply the
cut edges. This gives the forbidden power.
\end{proof}

\subsection{Prediction and packing}\label{sec:predict}

A predictor is a function of the given data. Independent randomisation
cannot improve its best success probability. We say that a variable
$X$ is \emph{diffuse given $W$ on $E$} if
\begin{equation}\label{eq:diffuse}
            \E\max_a\Pr(E,X=a\mid W)=o(1).
\end{equation}
The left side is the best probability of being correct and in $E$.
Diffuseness passes to subevents and to data that are functions of $W$
on the event. All conditional probabilities start with the unrestricted
law. In particular the atoms in \eqref{eq:diffuse} are subprobabilities.

Here is how we will apply Lemma~\ref{lem:reg}. Suppose that on a
positive event the walk images and labels are distinct, and that every
position in $U$ is diffuse given its record $(f,t)$ on this event.
Discard records on which the conditional event mass is below a small
constant. By \eqref{eq:diffuse} and Markov's inequality, we can also
discard a set of probability $o(1)$ so that every coordinate atom on
the event is uniformly $o(1)$. Each forbidden vertex then costs $o(1)$
conditional mass. Greedy avoidance gives a growing number of disjoint
interiors. Thus the record is rich on a positive event, and some
position in $U$ has two neighbours outside $U$.

The argument below density two now needs only a resampling step,
which we give in Appendix~\ref{app:low}. For the rest of the main text
take $\lambda\ge2$.

\subsection{A test at a pendant position}

A \emph{pendant position} is a leaf of $I$. For such a position
with $r$ roots, draw a stationary image $X$ in its class.
Choose a distinct list $f$ of $r$ neighbours in $G$ by any kernel depending on
$X$ and private randomness, then take an independent ordinary step $Y$ from
$X$ in $H$. Except on an arbitrarily small fixed mass,
\begin{equation}\label{eq:pendant}
                         |N_G(f\cup\{Y\})|\le C_0 .
\end{equation}
Here $N_G(F)$ denotes the set of common neighbours. Indeed, a failure gives a
positive event with the count tending to infinity on a subsequence. The
singleton then has an increasing packing with its labels and its one exterior
value fixed. The registration lemma uses a physical root of the neighbouring
position as reference and the proper complementary tree. Its boundary step is
fresh given the singleton and its labels, as required. Coincidence with the
list costs $O(1/d)$. This would embed the power.

Apply the test first with $H=G$ and ordinary labels. On a repetition
within the labels use any distinct list at $X$ instead, changing
probability by at most $O(1/d)$. In the original walk the probability
of at most $C_0$ centres is $O(C_0/(np^{r+1}))$, by counting lists
and using the stationary walk mass bound. If $r<q$ then
$np^{r+1}\ge M\to\infty$, a contradiction. Hence $r=q$ by
\eqref{eq:bal}. In \eqref{eq:pendant} we may in particular use a
conditioned $q$-list followed by one fresh step. The bound also holds for
every actual ordinary star of $q+1$ steps in that class.

\section{Choosing the sampling law}\label{sec:scores}

We need to control two quite different probabilities. A set of labels
can be unusually likely at a given position. Conversely an observed
neighbour can be unusually likely given the rest of the observations.
The same family of scores will control both.

\subsection{A score for lists of neighbours}

Fix a class $C$ of $G$ and $2\le j\le q$. For a law $\mu$ on ordered
lists of $j$ distinct vertices of the opposite class, put
$W_\mu(x)=\Pr_{f\sim\mu}(f\subseteq N_G(x))$ for $x\in C$.
Here inclusion refers to all entries. Maximise
$\sum_{x\in C}\log W_\mu(x)$ over the finite probability simplex.
A maximiser exists by compactness, taking $\log 0=-\infty$.
It has all coverages positive since all degrees eventually exceed
$q$, so the uniform law gives finite value. Write $W$ for the maximising coverage.
The directional derivative towards the point mass at any list $F$
is nonpositive. Thus
\[
               \sum_{x\in N_G(F)}\frac1{W(x)}\le |C|.
\]
Mix the maximising law equally with the uniform law to obtain $\mu_j$.
Use the notation on both classes and put
\[
 D_j(x)=\max\{1,p^{-j} W_{\mu_j}(x)\},\qquad
 \Delta=D_q,\quad
 \gamma=\frac1{q-1},\qquad
 S=\min\bigl\{p^{-1},\min_{2\le j\le q}D_j^{1/(j-1)}\bigr\}.
\]
The uniform part gives $W_{\mu_j}(x)\gtrsim p^j$. By the contribution
of the maximising law,
\begin{equation}\label{eq:delta}
       \sum_{x\in N_G(F)}\frac1{D_j(x)}\le 2np^j
                      \qquad (F\text{ distinct},\ |F|=j,\ 2\le j\le q).
\end{equation}

A \emph{conditioned list} at $x$ is drawn from $\mu_j$ conditional
on lying in its neighbourhood in $G$. Its mass at $f$ is at most
$Cp^{-j}\mu_j(f)/D_j(x)$. An \emph{ordinary label} is an independent
$P$-step in $H$ with mass at most $Cp^{-1}\nu(f)$. We call $\mu_j$
and $\nu$ the respective comparison laws.

\begin{lemma}[An observed neighbour]\label{lem:post}
Suppose that given $X,Z$ the variable $Y$ is an ordinary step from
$X$. Put $\theta(y)=\Pr(Y=y\mid Z)$. Let $E$ be an event, possibly
depending on further variables. If $X$ is diffuse given $Z,Y$
on $E$, then on $E$ outside arbitrarily small fixed mass,
\begin{equation}\label{eq:posterior}
                          n\theta(Y)\lesssim S(Y).
\end{equation}
\end{lemma}

\begin{proof}
Let $\pi$ be the law of $X$ given $Z$ and write $u_b(x)=\Pr(E,X=x\mid Z,Y=b)$.
Outside $E$-mass $\eta+o(1)$ keep records with $\sum_x u_b(x)\ge\eta$ and with
maximum atom at most some $\delta_n\to0$. Given $Z$, at each retained $b$ the
distinct $j$-tuples have mass at least $\eta^j/2$ under $u_b^{\otimes j}$.
Since $\theta(b)u_b(x)\le\pi(x)P(x,b)$,
\[
       \sum_{b\ {\mathrm{retained}}}\frac{\theta(b)^j}{D_j(b)}
       \lesssim d^{-j}\sum_{F\ {\mathrm{distinct}}}\pi^{\otimes j}(F)
                \sum_{b\in N_G(F)}\frac{1}{D_j(b)}
       \lesssim n^{1-j}.
\]
Thus $(n\theta(Y))^{j-1}/D_j(Y)$ has bounded expectation on the retained mass.
Apply Markov for each $j$ and use the trivial $\theta(b)\lesssim1/d$.
\end{proof}

The notation for an arbitrarily small loss means that for each
$\eta>0$ the implied constant can be fixed so that the exceptional
mass is at most $\eta$ for all large indices. In particular the law
$\theta$ in \eqref{eq:posterior} is formed before restricting to $E$.

\subsection{Finding a position where branches meet}

In the experiments below the root labels at different positions are
independent given the walk, with each law reading only its own position. At a
given position the labels are either ordinary steps or one conditioned list,
or a combination drawn independently. Write $\rho_z$ for the product of their
comparison laws and $B_z(X_z)$ for $D_j(X_z)$ if a list of length $j$ was
conditioned and one otherwise. For any specified labels $f_z$,
\begin{equation}\label{eq:label}
       \Pr(f_z\mid X_z)\lesssim p^{-r_z}\rho_z(f_z)/B_z(X_z).
\end{equation}
The labels and walk images are distinct outside $o(1)$ mass by
Section~\ref{sec:setup}. At the same position an independent ordinary label
hits a list with probability $O(1/d)$.

Choose an origin of $I$ and traverse the tree away from it. A downward subtree
consists of a position and all its descendants. For a downward subtree $D$,
let $W$ consist of all its physical labels and, when $D\ne I$, the walk image
of its parent outside $D$. Call this extra image the anchor. For $D=I$,
\eqref{eq:bal} and \eqref{eq:label} give, at specified walk values and labels,
\begin{equation}\label{eq:whole}
    \Pr(X_I,W)\lesssim M^{-|I|}p^{1-w(I)}\prod_{z\in I}\rho_z(f_z)
                 \le M^{-|I|}\prod_{z\in I}\rho_z(f_z).
\end{equation}
Indeed, there is one stationary factor and $|I|-1$ ordinary steps. Thus no
predictor of the entire walk from its labels has positive success.

Starting with a given positive event, choose a maximal set of positions of $D$
jointly predicted from $W$ on a positive part of it. Maximality is over
subsequences as well as choices of predictors. Restrict to success and call
the resulting event $E$. Passing to subsequences, all other positions are
diffuse given $W$ on $E$, since otherwise we could add one to the set. For
$D=I$ at least one position is diffuse by \eqref{eq:whole}. Distinctness and
\eqref{eq:pendant} on any fixed finite set of applicable stars can now be
imposed with arbitrarily small fixed losses.

For any connected component $V$ of the diffuse positions consider
its labels and the walk images of all its neighbours outside $V$.
These data are determined by $W$ on $E$, since each exterior value is
predicted or is the anchor. Before restriction the exterior steps
are fresh given the walk and labels on $V$. By Section~\ref{sec:predict}
there is a position $x\in V$ with at least two neighbours in
$I\setminus V$. We call such a position a \emph{fork}. Registration
always uses the original tree, including any part outside $D$.

First take $D=I$. Choose $V$ whose nearest position to the origin is as deep
as possible. Choose a position $x\in V$ with at least two exterior neighbours,
supplied by registration. Only one of these can be towards the origin. Thus
$x$ has $m\ge1$ children outside $V$ inside $D$. Each starts a wholly
predicted side by maximal depth of $V$. The other children are diffuse.

Write $J$ for any one of the $m\ge1$ wholly predicted downward sides at $x$,
with first position $y$ and image $Y$. Omit the physical labels of $J$ from
$W$, leaving $W'$. Before restriction, $Y$ is a fresh step from $X_x$ given
$X_x,W'$. Since $(Y,W')$ is a function of $W$ on $E$, $X_x$ is diffuse given
these data. By \eqref{eq:posterior} the law $\theta$ of $Y$ given $W'$
satisfies $n\theta(Y)\lesssim S(Y)$ at arbitrarily small loss.

Given $Y$ the remaining $|J|-1$ steps and all labels of $J$ use the original
laws. A specified prediction of this whole side, including its first position,
therefore costs at most
\begin{equation}\label{eq:one}
    C M^{-|J|} p^{1-w(J)} S(Y)\prod_{z\in J}B_z(X_z)^{-1}
\end{equation}
relative to the true marginal of $W'$ and the independent physical comparisons
for $J$. This comparison measure supplies all predictor inputs. If the product
of the denominators is at least $S(Y)$ on the retained event, \eqref{eq:bal}
gives a contradiction by summing over the inputs.

\subsection{An order on the host edges}

Name the two host classes $A,B$ so that $S(X_A)\le S(X_B)$ on at least half of
the host edges. Keep those edges and prune at degree $d/8$. We may further
keep any fixed positive fraction and prune at a sufficiently small constant
times $d$. Use the class names also for the target, preserving its prescribed
correspondence.

We claim we may assume $I$ has a pendant position in $A$ and
\begin{equation}\label{eq:ordered}
                     \Delta(X_A)\le S(X_B)
\end{equation}
on every retained edge. We use \eqref{eq:one} in a preliminary experiment on
$D=I$, choosing conditioned lists at every position with $r_z\ge2$, ordinary
labels elsewhere. Use \eqref{eq:whole} for the whole walk.

We will use a simple tail observation. For any finitely supported
subprobability measure on the line, the points whose non-strict upper tail has mass
below $a$ have total mass at most $a$. Indeed, take the tail from the
least such support point, if there is one. The same holds for lower
tails. In particular, atoms cause no loss in any of these comparisons.

Require the function equal to $\Delta$ on $A$ and $S$ on $B$ to be
nondecreasing every two steps away from the origin. This occurs on a positive
event. Indeed, expose the walk by drawing all children of a vertex $v$ at
once. Given just its image, the image of its parent has the ordinary step law
by reversal. If the prefix requirements have probability at least $\eta$, the
non-strict upper tail at the parent's score is at least $\eta/2$ except on
original probability at most $\eta/2$. On the rest all $j$ new children can
satisfy the requested order, retaining at least $(\eta/2)^{j+1}$ of original
probability. The traversal is finite.

Apply the preceding prediction argument. Every side $J$ contains a pendant
with $q$ roots. If there is no pendant in $A$, choose such a pendant in $B$.
Its denominator is at least $S(Y)$ by the two-step order, using $S(X_A)\le
S(X_B)$ on the first step towards it if $y\in A$. This contradicts
\eqref{eq:one}. Likewise, if $S(X_B)\le\Delta(X_A)$ on a positive fraction of
edges, first work on that fraction and prune. A pendant in $B$ still suffices.
For a pendant in $A$, use $S(Y)\le\Delta(Y)$ when $y\in A$ and the reverse
edge inequality on the first step when $y\in B$. Again \eqref{eq:one} is
impossible. Keeping the remaining edges and pruning proves \eqref{eq:ordered}.
In particular $\Delta(X_A)\le p^{-1}$.

For $q=2$ the preliminary experiment gives a contradiction already. If the
fork $x$ lies in $B$, take any wholly predicted child
subtree at $x$. Its first image $Y$ lies in $A$, where
$S(Y)\le\Delta(Y)$. The two-step order again gives a pendant
whose denominator is at least $S(Y)$, whichever class contains it.
If instead $x\in A$, we can apply the pendant test in $A$. The fork
has at least two observed exterior neighbours and at least one root. If it has
one root, the three actual steps give \eqref{eq:pendant}. If it has two, use
its conditioned pair and one exterior step. In both cases $X_x$ would be
restricted to a bounded set by observed data on positive mass, contradicting
diffuseness.

\section{A common threshold}\label{sec:rank}

We now have $q\ge3$. Use $H$ satisfying \eqref{eq:ordered}, with a
pendant position of $I$ in $A$. Take a new stationary walk on the
whole interior. The following law will leave one ordinary label at
each position of $B$. We will compare it with the parent of that
position, which is another ordinary neighbour.

\begin{itemize}
\item In $A$, use a conditioned $q$-list when $r=q$ and otherwise take ordinary steps.
\item In $B$, take one ordinary step first. For $r=2$ take another ordinary
step. For $r\ge3$ take a conditioned $(r-1)$-list independently of the first
step.
\end{itemize}
Except where we explicitly change a pair of labels, these laws are
fixed from now on. Write
\[
 b_z=\begin{cases}
        \ind_{\{r_z=q\}}&z\in A,\\
        \max(0,r_z-2)&z\in B,
      \end{cases}
 \qquad b(F)=\sum_{z\in F} b_z.
\]

\begin{lemma}\label{lem:rank}
There is a function $\tau=\tau(X_I)\in[1,p^{-1}]$ of the walk
with the following properties on a positive walk event.
\begin{itemize}
\item Every $A$ position with $r=q$ has $\Delta\ge\tau$. Every other $A$
position has $\Delta\le\tau$.
\item Every $B$ position has $S\ge\tau$.
\item At the image of every $B$ position, both non-strict tails at $\tau$ of $\Delta$
on a uniform $H$-neighbour have mass at least a fixed $\eta_0>0$.
\end{itemize}
In particular, $B_z(X_z)\ge\tau^{b_z}$ at every position.
\end{lemma}

\begin{proof}
For $v\in B$ with $d_H(v)>0$ and $0<\eta\le1/2$, let
$[l_\eta(v),h_\eta(v)]$ be the interval of thresholds at which both
non-strict tails of $\Delta$ under $P(v,\cdot)$ have mass at least
$\eta$. Decreasing $\eta$ only enlarges this interval. We keep $\tau$
in all intervals visited so far, decreasing $\eta$ finitely many times.
This gives $S(v)\ge\tau$ by \eqref{eq:ordered}. As $|I|\ge2$, we can
start at a fixed $B$ position $z_0$ of $I$ and set
$\tau=l_{1/2}(X_{z_0})$ throughout. Use breadth-first order from $z_0$ for
this construction only. Low and high refer to $r<q$ and $r=q$ respectively,
including at equality of the scores.

A step from a visited $B$ position to $A$ can satisfy either requested
inequality with probability at least $\eta$. For a new $A$ position of score
$s$ reached from $v$, suppose there are $j$ fresh $B$ children in the interior
walk. Expose those children together, skipping this test for $j=0$. In the low
case $s\le\tau$, require for each new image $v'$ that
\[
               h_{\eta'}(v')\ge h_{\eta'}(v),\qquad l_{\eta'}(v')\le s .
\]
In the high case $s\ge\tau$, require instead
\[
               l_{\eta'}(v')\le l_{\eta'}(v),\qquad h_{\eta'}(v')\ge s .
\]
These give the required interval inclusion even when the high position is
internal. If the prefix has probability at least $\delta$, choose
$0<\eta'\le\eta$ so small that $j\eta'<(\delta/2)^{j+1}/2$. Given just the
current image, the preceding $v$ has the ordinary step law by reversal. The
non-strict upper or lower tail at a sample has mass below $\delta/2$ on
probability at most $\delta/2$. Thus the first requirements for all children
together retain at least $(\delta/2)^{j+1}$ of original probability. Failure
of a second requirement costs at most $\eta'$ per child by reversal on the new
edge. Proceed through the interior tree.

Take $\eta_0$ to be the final value of $\eta$. For the assertion on
$B_z$, use $D_{r-1}\ge S^{r-2}$ in class $B$ when $r\ge3$.
\end{proof}

Return to the original traversal. Set
\begin{equation}\label{eq:slope}
 h=\frac{\log\tau}{\log(1/p)}\in[0,1],
 \qquad \alpha=\gamma+\xi,\qquad
 \xi=
 \begin{cases}
  1/10 & 3\le\lambda\le4,\\
  (q-3-\varepsilon)/(2(q-1)(q+1)) & \text{otherwise},
 \end{cases}
\end{equation}
where $\varepsilon=q+1-\lambda\in(0,1]$. The exact choice of the
positive constant $\xi$ will enter only in the numerical estimates.
In particular $\alpha=3/5$ for $q=3$.

\subsection{Sorting a first label}

All labels except the first ordinary label $g$ at each $B$ position in $I$ can
be drawn now. Generate these first labels from descendants towards ancestors.
We impose a positive event on which each $\Delta(g)\le\tau$ and a further
comparison holds for downward branches.

Consider a $B$ position of image $v$ with parent image $X$ in $I$, where the
parent has fewer than $q$ roots. Let $o$ denote the physical labels in the
whole descending side of this position, except $g$. Given $v$, let $L_v$ be
the law of $o$ before restrictions. Set
\[
 \sigma_1(o)=\sum_v \nu(v)L_v(o),\quad
 r_o(u)=\frac{\Pr(g=u\mid o)}{\nu(u)}
       =\frac{\sum_v P(u,v)L_v(o)}{\sigma_1(o)},\quad
 R_o(u)=\tfrac12(1+r_o(u)).
\]
We use the unrestricted law and omit terms off the support. The equality
follows by reversal. For $T(u)=\max(2,\Delta(u))$ put
\[
        \ell_o(u)=\max\left(0,\min\left(\gamma,
                           \frac{\log R_o(u)}{\log T(u)}\right)\right).
\]
Partition $[0,\gamma]$ into $N$ intervals of length at most $\xi$. Require
\begin{equation}\label{eq:sort}
       \Delta(g)\le\Delta(X),\qquad \ell_o(g),\ell_o(X)
                                    \text{ in the same interval}.
\end{equation}
Given $v,o$ in the unrestricted law, $X$ is an ordinary neighbour.
On each interval of slopes, take the subprobability law of $\Delta$
under $P(v,\cdot)$ restricted to that interval, without normalising.
By the tail observation in Section~\ref{sec:scores}, the total loss
where $X$ has lower tail less than $\delta$ in its own interval
is at most $N\delta$. Choose $\delta$ small after the previous
requirements have positive probability. Given all variables already
drawn, $g$ is still fresh with law $P(v,\cdot)$. Thus it can satisfy
\eqref{eq:sort} with probability at least $\delta$, in which case
$\Delta(g)\le\Delta(X)\le\tau$ by Lemma~\ref{lem:rank}.

At a $B$ position with no parent in $I$ or with a $q$-root parent, impose only
$\Delta(g)\le\tau$, using the threshold interval. This proves the assertion by
finitely many steps. All comparisons use the original, unrestricted laws for
the fixed traversal.

To see the purpose of the logarithm, suppose the two likelihoods
$R_o(g)$ and $R_o(X)$ grow like powers of their local scores.
Ordering just the scores would say little about their ratio.
The common interval also compares these two powers.
An error of $\xi$ in the exponent is affordable. The number of
intervals stays fixed as the host grows.

\section{Two walks with the same observations}\label{sec:pair}

Fix a position $x\in A$ with fewer than $q$ roots and write $X=X_x$.
We describe a record $O=(\Omega,\mathbf Y)$ of observations around
$x$. There are $r_0$ direct steps in $\Omega$ and $m$ more direct
steps $\mathbf Y=(Y_1,\ldots,Y_m)$ that we distinguish. All are
ordinary steps from $X$, independent given $X$, with
\[
                       1\le m\le t=q-r_0.
\]
They can be labels or images of adjacent positions. The remaining
entries of $\Omega$ come from $k_d$ other downward branches and
possibly the upward branch, whose presence is indicated by
$k_u\in\{0,1\}$. Other parts of the walk may be left unobserved.

On each additional branch, let $v$ be the first image and $g$ its
first ordinary label. The record on this branch consists of $g$ and
other data $o$. Given $v$, the images $g,X$ are independent ordinary
neighbours and independent of $o$, whose law is $L_v$. For a downward
branch take exactly the data $o$ of Section~\ref{sec:rank}. In the
upward direction any such $L_v$ is allowed. The different branches
and direct steps are independent given $X$, before event restrictions.
We keep $q\ge3$ and the same graph $H$. The event $E$ and threshold
$\tau$ below may read variables outside this marginal experiment.
In particular, the observations need not determine $\tau$.

\begin{lemma}[Comparison]\label{lem:compare}
Suppose that on a positive event $E$ the direct values are distinct,
$\Delta(X)\le\tau$, each additional branch satisfies $\Delta(g)\le\tau$
and the downward ones satisfy \eqref{eq:sort}. Suppose that the first
image of each additional branch is diffuse given $O$ on $E$. Write
$\sigma$ for the unrestricted marginal of $O$. There is a probability
$\mu$ on $\Omega$ depending only on the unrestricted laws, independent
of $E$, $\tau$ and the loss tolerance, such that outside arbitrarily
small fixed loss on $E$,
\begin{equation}\label{eq:comparison}
  \sigma(O)\lesssim\tau^\kappa\mu(\Omega)\prod_{i=1}^m\nu(Y_i),
      \qquad \kappa=\frac mt(1+\alpha k_d+2\gamma k_u).
\end{equation}
When $m=t$, we may take $\mu$ to be a product, with a stationary law
for each of the $r_0$ steps and one probability per additional branch.
\end{lemma}

The essential point is the separate stationary factor for every
$Y_i$. We can later specify these values as functions of other
observations. When $m=t$ we will also need to separate a particular
one of the $r_0$ steps. None of the comparison laws requires knowledge
of the realised value of $\tau$.

\subsection{The likelihood from either side}

We prove Lemma~\ref{lem:compare} in stages. First fix one additional
branch and use $\sigma_1,r_o,R_o$ as in Section~\ref{sec:rank},
also in the upward direction. On this branch the unrestricted law of $g$
given $o$ is the same as that of $X$ given $o$. We shall need
an estimate at the actual $X$.

Outside arbitrarily small fixed loss on $E$ we have
\begin{equation}\label{eq:either}
                r_o(X)\lesssim\max(\Delta(X),\Delta(g))^\gamma .
\end{equation}
Although $v$ is diffuse given $o,g$, it might be predictable given $o,X$.
First, \eqref{eq:posterior} at $g$ gives $r_o(g)\lesssim\Delta(g)^\gamma$. Let
$a_u(v)=\Pr(v\mid o,g=u)$ be the unrestricted posterior. On actual edges with
$a_X(v)\ge c$ for a small fixed $c>0$, Bayes' rule gives
\[
           r_o(X)=r_o(g)\frac{\nu(g)}{\nu(X)}
                                  \frac{a_g(v)}{a_X(v)}
                          \lesssim r_o(g)/c .
\]
Here $P(v,X)=P(v,g)=1/d_H(v)$ cancels even for irregular $H$.
For the remaining event $F=E\cap\{a_X(v)<c\}$, the conditional submeasure of
$v$ on $F$ given $o,X$ has every atom at most $c$. Discard observations where
the total mass is below $\eta$, at cost at most $\eta$. For $c$ small enough
in terms of $\eta,q$, the mass of distinct $q$-tuples under its $q$-fold
product is at least $\eta^q/2$. The proof of \eqref{eq:posterior} at order $q$
with the fresh step $X$ applies with this fixed bound. It gives
$r_o(X)\lesssim\Delta(X)^\gamma$, proving \eqref{eq:either}.

\subsection{A bounded list of alternatives at each observed label}

For each $v\in B$ there are sets $J(v,g)$ of uniformly bounded size at each $g\in
N_H(v)$ such that for every $z\ne v$ in the class of $v$,
\begin{equation}\label{eq:flow}
     \sum_{g:\,z\notin J(v,g)}
           \frac{P(v,g)P(z,g)}{\nu(g)\Delta(g)^\gamma}\lesssim1 .
\end{equation}
To see this, form a bipartite incidence graph on the rows $g\in N_H(v)$ and
the columns $z\ne v$, with an incidence for $g\sim_H z$. Give each incidence
weight $a_g=\Delta(g)^{-\gamma}$. For any row set $U$ and column set $Z$ put
$u_g=|N_H(g)\cap Z|$. By \eqref{eq:delta} with $v$ and $q-1$ distinct members
of $Z$,
\[
           \sum_{g\in U}\binom{u_g}{q-1}/\Delta(g)
                          \lesssim |Z|^{q-1}np^q.
\]
Using $u\lesssim 1+\binom{u}{q-1}^{\gamma}$ and H\"older gives
\[
\begin{aligned}
      \sum_{g\in U} a_g u_g
       &\lesssim \sum_{g\in U} a_g+
           |U|^{1-\gamma}(|Z|^{q-1}np^q)^\gamma\\
       &\lesssim \sum_{g\in U} a_g+np^2|Z|.
\end{aligned}
\]
In the last step we used $|U|\lesssim np$ and $(q-1)\gamma=1$.

Consequently the weight of each incidence can be split between its endpoints
with row capacities $C a_g$ and column capacities $Cnp^2$. Use a flow
network in which each incidence sends its weight along uncapacitated
arcs to its two endpoints. The displayed inequality gives the cut
condition for every set of incidence nodes by taking
its row and column projections. Assign each incidence entirely to an endpoint
that received at least half, doubling the capacities. At each row put the at
most $2C$ columns assigned there into $J(v,g)$. The remaining column loads and
$P(v,g)P(z,g)/\nu(g)\lesssim1/(np^2)$ give \eqref{eq:flow}.

In two ordered copies sharing the observations, write $v,z$ for
the respective first images. Call this pair allowed when $z\ne v$
and $z\notin J(v,g)$. Given $v,g$, these restrictions exclude only
a bounded list of second images.

\subsection{A downward side}

Use comparison probability $\rho_{\mathrm{d}}(g,o)=\sigma_1(o)\nu(g)R_o(g)$,
normalised since $\sum_g\nu(g)r_o(g)=1$. At tested
values, by \eqref{eq:sort} and \eqref{eq:either},
\begin{equation}\label{eq:down}
        \frac{\Delta(g)^\gamma}{R_o(g)}
                         \lesssim\frac{T(X)^\alpha}{R_o(X)}.
\end{equation}
Indeed $R_o(g)\ge T(g)^{\ell_o(g)}/2$ and $R_o(X)\lesssim T(X)^{\ell_o(X)}$.
Now $T(g)\le T(X)$, $\gamma-\ell_o(g)\ge0$, and $\ell_o(g)\ge \ell_o(X)-\xi$.

For fixed $X$ the mass of a branch assignment $(v,g,o)$ is
$P(X,v)P(v,g)L_v(o)$. In each copy at $X$ multiply the local walk mass by
$T(X)^{-\alpha/2}$. For two fixed centre images $X,X'$, sum their product over
allowed pairs and shared observations on this side, dividing by $\rho_{\mathrm{d}}$. The result is bounded by a constant. In fact, at fixed $v,z,o$,
\eqref{eq:down} in the two copies and \eqref{eq:flow} bound the sum over $g$
of
\[
      T(X)^{-\alpha/2}T(X')^{-\alpha/2}
                   \frac{P(v,g)P(z,g)}{\nu(g) R_o(g)}
\]
by $C/\sqrt{R_o(X)R_o(X')}$. Sum over the first images, dropping further
restrictions. The factor of the first copy is $\sum_v
P(X,v)L_v(o)=\sigma_1(o)r_o(X)$, and similarly for the second. After dividing
by $\sigma_1(o)$, the sum over $o$ is bounded by a constant times
\[
                 \sum_o \sigma_1(o)\sqrt{r_o(X)r_o(X')}\le1.
\]
Here we used $r_o(u)\le2R_o(u)$ and $\sum_o\sigma_1(o)r_o(u)=1$.

\subsection{The upward side}

Use comparison $\rho_{\mathrm{u}}(g,o)=\sigma_1(o)\nu(g)$. Put
$A(X,g)=\max(\Delta(X),\Delta(g))$ and give each copy weight
$A(X,g)^{-\gamma}$. By \eqref{eq:either} that weight is at most
$C\Delta(g)^{-\gamma/2}/\sqrt{r_o(X)}$ at contributing entries, since
$r_o(X)>0$ and $\Delta(g)\le A(X,g)$. Use
\eqref{eq:flow} for $g$, and then sum over $v,z,o$ exactly as above. The
paired weighted cost is again bounded. All these estimates used only local
tests that do not read any direct step. The inequality $A(X,g)\le\tau$ will be
used only when returning to the original event.

\subsection{Combining the branches}

Let $\rho_0$ be the product of the comparison laws just constructed
and the $r_0$ stationary factors for direct steps in $\Omega$.
Write $\sigma_\Omega$ for the unrestricted marginal of $\Omega$.
Use the following laws on $\Omega$ and on $O$, respectively,
\[
      \mu=
      \begin{cases}
         \rho_0 & m=t,\\
         (\rho_0+\sigma_\Omega)/2 & m<t,
      \end{cases}
      \qquad \rho_{\mathrm{ref}}=\mu\otimes\nu^{\otimes m}.
\]
The mixture will let us interpolate between observing zero and $t$
further steps. We take it before inserting the $Y_i$, so that each
$Y_i$ keeps its own stationary factor.

Write $Z$ for the product of the local weights and a factor for the centre,
\[
           Z=\Delta(X)^{-1/2}T(X)^{-\alpha k_d/2}
                             \prod_{\text{upward branch}} A(X,g)^{-\gamma}.
\]
Give each copy weight $Z^{m/t}$. On the event,
$Z^{m/t}\gtrsim\tau^{-\kappa/2}$. Its formula does not use $\tau$.
Given a loss tolerance $\varepsilon_0>0$, put $\delta=\varepsilon_0/5$.
Impose \eqref{eq:either} for all additional branches at a combined
loss of at most $\delta$. Continue to write $E$ for this smaller event,
which inherits diffuseness. For each $o$ with $\sigma(o)>0$, take
two independent copies of the entire experiment, requiring $O=o$
and $E$ in both and allowed pairs on each additional branch.
Call the joint mass with these weights $A_0(o)$. The thresholds need
not agree. Since $\rho_{\mathrm{ref}}$ is positive on this support, we can
divide by it. We claim that
\begin{equation}\label{eq:energy}
                   \sum_{o:\,\sigma(o)>0} A_0(o)/\rho_{\mathrm{ref}}(o)\lesssim1 .
\end{equation}

First let $m=t$. We only need the local branch tests
\eqref{eq:either} and \eqref{eq:sort} where applicable, the pair
exclusions and distinctness of the direct values. Drop all other
restrictions. At two fixed centres the additional branches now sum
separately, each giving a bounded factor by the preceding estimates.
What remains is the square for $r_0+t=q$ distinct ordinary steps, with
weight $\Delta^{-1/2}$ per centre. For such a list $f$ write
$a_f(X)=\nu(X)\prod_i P(X,f_i)$. By Cauchy--Schwarz and
\eqref{eq:delta},
\[
  \left(\sum_X a_f(X)/\sqrt{\Delta(X)}\right)^2
     \le\left(\sum_X a_f(X)\right)\left(\sum_X a_f(X)/\Delta(X)\right)
     \lesssim\left(\sum_X a_f(X)\right)\prod_i\nu(f_i).
\]
Divide by $\prod_i\nu(f_i)$ and sum over $f$ to get \eqref{eq:energy}.

Now let $m<t$. Keep the local branch tests, the pair exclusions and
distinctness of the $r_0$ direct values in $\Omega$. Remove the $m$ shared steps from
both copies. On pairs sharing $\Omega$ take the product of their
unrestricted masses divided by $\mu(\Omega)$, without the weights.
The resulting measure $\mathcal D$ has mass at most
$\sum_\omega \sigma_\Omega(\omega)^2/\mu(\omega)\le2$.
At fixed centres $X,X'$ the cost of restoring the $m$ steps, including
the stationary divisors, is at most $C B^m$, where
\[
           B=\frac{|N_H(X)\cap N_H(X')|}{np^2}.
\]
This follows by summing $P(X,y)P(X',y)/\nu(y)$ over common neighbours.
Writing $Z'$ for the second weight before taking powers, H\"older gives
\[
 \int B^m(ZZ')^{m/t}\,d\mathcal D
 \le 2^{1-m/t}
          \left(\int B^tZZ'\,d\mathcal D\right)^{m/t}.
\]
Where the centres have at most $4q$ common neighbours the last
integral is bounded since $np^2\to\infty$ and $Z,Z'\le1$.
Otherwise a fixed fraction of the ordered $t$-tuples of common
neighbours are distinct and avoid the $r_0$ direct values.
Each contributes at least a constant times $(np^2)^{-t}$ to the
overlap of $t$ shared steps relative to $\nu^{\otimes t}$.
We can therefore dominate $B^t$ by inserting $t$ such steps.
Since $\mu\ge\rho_0/2$, the computation for $m=t$ bounds the result.
These extra steps are used only with \eqref{eq:delta}.
This proves \eqref{eq:energy}.

\subsection{Returning to the unrestricted law}

The weight estimate involves $\tau$, a random variable that may be
hidden from $O$. We take a conditional quantile to avoid a loss
depending on the number of possible thresholds.

With $\delta$ and $E$ as fixed above, let $s_0(o)$ be the least
threshold $s$ such that
\[
                   \Pr(E,\tau\le s\mid O=o)\ge\delta.
\]
Such a value is at least one because $\tau\ge\Delta(X)\ge1$ on $E$.
Discard observations for which no such value exists, and outcomes
with $\tau<s_0(O)$. For each $o$ the discarded conditional event mass
is at most $\delta$, including at atoms. By diffuseness and Markov's
inequality, we can also discard a set of observations of vanishing
probability so that the maximum conditional atom on $E$ for each
first image of an additional branch tends to zero uniformly.

For each remaining $o$, two conditional copies on $E$ with thresholds at most
$s_0(o)$ have mass at least $\delta^2$. The mass excluded at any given branch
is $o(1)$. Indeed, fixing the first copy and the shared $g$ excludes only a
bounded list of second images by equality or membership in $J(v,g)$. Use the
atom bound for the second copy. Applying the lower bound for
$Z^{m/t}$ to each copy gives
\[
                    A_0(o)\gtrsim\delta^2\sigma(o)^2/s_0(o)^\kappa .
\]
This estimate uses the event $E$ of \eqref{eq:energy}, before discarding
the low thresholds. Thus outside a further loss of at most $\delta$,
\begin{equation}\label{eq:quantile}
                      \sigma(O)\lesssim s_0(O)^\kappa \rho_{\mathrm{ref}}(O),\qquad
                      \tau\ge s_0(O).
\end{equation}

To obtain \eqref{eq:quantile}, integrate
$\sigma(o)/(\rho_{\mathrm{ref}}(o)s_0(o)^\kappa)$ against $\sigma$ on
the remaining records. The integral is bounded in terms of $\delta$
by \eqref{eq:energy}, so Markov's inequality incurs at most another
$\delta$ of loss for a suitable constant. This proves
Lemma~\ref{lem:compare}.\hfill$\square$

\section{Passing a likelihood to the parent}\label{sec:induct}

For a position and all its descendants write $F$ for that subtree and $W_F$
for its physical labels. Write $\sigma_F$ for their stationary marginal. For
$F\ne I$ let $c$ denote its anchor, the image of the parent of its first
position. Put
\[
       K_F(W_F\mid c)=\Pr(W_F\mid c),\qquad
       R_F(c)=\frac{K_F(W_F\mid c)}{\sigma_F(W_F)} .
\]
The dependence of $R_F$ on the observed labels is suppressed. This is the
ratio of the posterior probability of $c$ to its stationary probability. Both
probabilities are taken before any event restrictions.

The factor $\tau^{b(F)}$ measures the combined gain from the
conditioned lists in $F$. At densities between three and four it
will suffice to keep only part of this gain. Define
\[
 \beta(F)=
 \begin{cases}
  \min\{b(F),K\},\quad K=1+\alpha(1+(\lambda-3)/h)
                & q=3,\ h>0,\\
  b(F)           & \text{otherwise}.
 \end{cases}
\]
For $q=3$, $b(F)$ simply counts positions with three roots.
The same $K$ is used throughout a realisation of the walk.
The truncation leaves enough room in the induction when a branch
reveals too much about its first step.

\begin{lemma}[Likelihood bound]\label{lem:bound}
On the rank and sorting event of Section~\ref{sec:rank}, outside
arbitrarily small fixed loss, each proper downward subtree satisfies
\begin{equation}\label{eq:likelihood}
                   R_F(c)\lesssim M^{-1}p^{-w(F)}\tau^{-\beta(F)} .
\end{equation}
\end{lemma}

The proof of Lemma~\ref{lem:bound} runs through
Section~\ref{sec:three}. We induct on $|F|$ and include a terminal
step at $F=I$ where we seek a contradiction. The smaller subtrees
are tested on the same walk, with their original exterior values.

\subsection{Probability conventions in the induction}

If \eqref{eq:likelihood} fails, there are $\eta_0>0$ and a
subsequence on whose $j$th member the event of
Section~\ref{sec:rank} contains a set of mass at least $\eta_0$ with
\[
                  R_F(c)> j M^{-1}p^{-w(F)}\tau^{-\beta(F)}.
\]
Work on these sets. A fixed upper bound for the ratio on any
positive subevent, even along a further subsequence, is a
contradiction. At $F=I$ start with the event of Section~\ref{sec:rank}
itself. At any stage we can fix finitely many discrete choices on a
positive subevent. Smaller-subtree estimates hold along every
subsequence and their losses may be chosen arbitrarily small. All
unrestricted marginals remain unchanged.

We use three elementary comparisons.

\begin{enumerate}
\item $\E[1/R_F(c)]\le1$ by cancellation. Thus \eqref{eq:likelihood}
for any smaller side $L$ implies $w(L)>0$ and, for $h>0$, $w(L)/h\ge \beta(L)$
at the retained outcomes for all large hosts. Indeed $1/R_L$ is bounded
outside arbitrarily small loss and $M$ diverges, so
$p^{-w(L)}\tau^{-\beta(L)}$ must exceed one. Also every such
subtree contains a pendant with $q$ roots, so $\beta(L)\ge1$.
\item For any deterministic probability $Q_0$ on the label records, the ratio
$Q_0(W_F)/\sigma_F(W_F)$ has expectation at most one. It is bounded outside
arbitrarily small fixed loss. Analogous comparisons hold for any marginal.
\item If $G_0$ is a positive event, discard records $W=(c,W_F)$ with
$\Pr(G_0\mid W)<\eta$ at a loss of at most $\eta$ from $G_0$. On the rest
$\Pr(W)\le\eta^{-1}\Pr(G_0,W)$. Omit $c$ for $F=I$.
\end{enumerate}
In particular, we may first bound the mass of a success event at a given
record by an \emph{unrestricted} marginal expression depending only on that
record and the specified predictions. We can estimate this expression at the
realised good assignment, even if the resulting bound contains $\tau$. This
order of operations avoids averaging a function of a hidden threshold over
multiple assignments.

\subsection{Paying for a specified first image}

Let $J$ be a downward subtree with $|J|\le |F|$. Write $y$ for its
first position, $Y$ for the image and $J'$ for a subtree starting at
any child of $y$. Given $Y$, the probability of the labels in $J$ is
\[
    L_J(W_J\mid Y)=\Pr(f_y\mid Y)\prod_{J'} K_{J'}(W_{J'}\mid Y) .
\]
At each outcome of the rank and sorting event where the induction
bound holds at all $J'$, use \eqref{eq:label} with
$B_y(Y)\ge\tau^{b_y}$. Outside arbitrarily small fixed loss this gives
\begin{equation}\label{eq:first}
    \nu(Y)L_J(W_J\mid Y)
       \lesssim M^{-1}p^{1-w(J)}\tau^{-\beta(J)}Q_J^*(W_J),
\end{equation}
where $Q_J^*=\rho_y\otimes\bigotimes_{J'}\sigma_{J'}$ is a probability
independent of $Y$. Indeed $1/n=M^{-1}p^\lambda$, and the saving before
truncation is the product of $B_y(Y)$ and the smaller factors
$\tau^{\beta(J')}$. We have
\[
       b_y+\sum_{J'}\beta(J')\ge \beta(J)
\]
by additivity of $b$ and truncation at the same level. We dropped
additional inverse powers of $M$. This estimate requires no predictions
of descendants. If $|F|=1$, the product is empty and we need no
induction hypothesis.

Suppose the first image of $F$ can be predicted from $W$ on positive mass. On
this success event the mass at any record is dominated by
$\nu(c)P(c,Y)L_F(W_F\mid Y)$ with the predicted $Y$. Since $P(c,Y)\lesssim
\nu(Y)/p$, \eqref{eq:first} and the three comparisons above give
\eqref{eq:likelihood} on a positive subevent, a contradiction. At $F=I$ the
stationary first factor gives at most $C M^{-1}Q_I^*(W_I)$ by \eqref{eq:bal},
again impossible.

\subsection{The component of the first position}

We may now suppose the first image of $F$ diffuse given $W$.
Maximise the jointly predicted set on a positive subevent as in
Section~\ref{sec:scores}, retaining distinctness and the applicable
pendant tests. Let $V$ be the component of diffuse positions
\emph{containing the first position}. By registration we can fix
a position $x\in V$ with at least two neighbours outside $V$.
This is already impossible for $|F|=1$. At least one exterior neighbour is a child,
necessarily predicted. Select all such children. Their subtrees $J_i$ may
contain further diffuse positions.

For one such child omit its subtree's labels from $W$ to get $W'$. As in
\eqref{eq:one}, $n\Pr(Y_i\mid W')\lesssim S(Y_i)$ at the actual image, since
$X_x$ is diffuse given $(W',Y_i)$ on success. In detail the success mass at a
record is at most
\[
              \Pr(W')\Pr(Y_i\mid W') L_{J_i}(W_{J_i}\mid Y_i)
\]
using its predicted value. The product of the first marginal and $Q_{J_i}^*$
supplies a probability law on all the predictor inputs. For the first position
of this side we may retain the actual denominator $B_y(Y_i)$ in the proof of
\eqref{eq:first}, using the smaller-side estimates only for its children. If
this denominator, or the factor $\tau^{\beta(J_i)}$ from \eqref{eq:first},
dominates $S(Y_i)$, summation using \eqref{eq:bal} gives a contradiction.

Here and below $y$ denotes the first position of $J_i$.
If $r_y\ge3$ in class $B$ then $D_{r_y-1}(Y_i)\ge S(Y_i)$.
In $A$ a $q$-list gives $\Delta(Y_i)\ge S(Y_i)$. For all other
positions in $A$ we have $S(Y_i)\le\Delta(Y_i)^\gamma\le\tau$
and $\beta(J_i)\ge1$. In each case the preceding comparison rules
out that child. Therefore $x\in A$ and every selected child lies in
$B$ with one or two ordinary labels. The same comparison would rule
out a child with a conditioned pair in $B$, a fact we shall use in
Section~\ref{sec:three}.

Write $X=X_x$, $r=r_x$, and let $e=1$ if $x$ is the first position
of a proper $F$, and zero otherwise. The only possible exterior
neighbour of $x$ towards the origin is the anchor when $e=1$.
Indeed, $V$ contains the whole path from $x$ to the first position.
Let $m$ be the number of selected children. Thus $m+e\ge2$.
If $r=q$, the conditioned list and one exterior step put $X$ in a
bounded set by \eqref{eq:pendant}. This contradicts diffuseness,
since a bounded list gives a successful predictor with positive
probability. If $r<q$, all the direct observations are ordinary.
Any $q+1$ would again give this contradiction. We have proved
\begin{equation}\label{eq:fork}
                  r\ge1,\qquad m+e\ge2,\qquad m\le t=q-r-e .
\end{equation}
In particular, for $q=3$ we have $r=1$ and $m=t=2-e$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.85cm,y=.86cm,thick,
    walk/.style={draw,circle,minimum size=5mm,inner sep=1pt,fill=white},
    known/.style={draw,rectangle,minimum size=5mm,inner sep=1pt,fill=black!13},
    arm/.style={draw,fill=black!4},every node/.style={font=\small}]
\foreach \offset in {0,8.8}{
\begin{scope}[xshift=\offset cm]
   \path[arm] (-2.4,-1.25)--(-3.4,-2.7)--(-1.4,-2.7)--cycle;
   \path[arm] (0,-1.25)--(-1,-2.7)--(1,-2.7)--cycle;
   \path[arm] (2.4,-1.25)--(1.4,-2.7)--(3.4,-2.7)--cycle;
   \draw (-2.4,-1.25)--(0,0)--(2.4,-1.25) (0,1.12)--(0,-1.25);
   \draw (0,0)--(1.6,.35);
   \fill (1.6,.35) circle(2.4pt) node[right] {$f_x$};
   \node[walk] at (0,0) {$X$};
   \node[known] at (-2.4,-1.25) {$Y_1$};
   \node[walk] at (2.4,-1.25) {};
   \node at (-2.4,-2.22) {$J_1$};
   \node at (2.4,-2.22) {$L$};
\end{scope}}
\node[walk] at (0,1.12) {};
\node[anchor=west] at (.4,1.12) {towards the origin};
\node[known] at (0,-1.25) {$Y_2$};
\node at (0,-2.22) {$J_2$};
\node at (0,-3.22) {Two selected children};
\begin{scope}[xshift=8.8cm]
\node[known] at (0,1.12) {$c$};
\node[anchor=west] at (.4,1.12) {anchor};
\node[walk] at (0,-1.25) {};
\node at (0,-2.22) {$L'$};
\node at (0,-3.22) {One selected child};
\end{scope}
\end{tikzpicture}
\caption{The two possibilities at a fork for $3\le\lambda<4$.
Squares are known images and open circles are diffuse.
A triangle denotes a subtree whose first image may be known
even if some others are diffuse. The number of further subtrees
such as $L,L'$ is arbitrary. At the origin of $I$ the upward
branch in the left panel is absent ($k_u=0$).}\label{fig:fork}
\end{figure}

\subsection{The other branches}

First fix on a positive subevent whether $h=0$ or $h>0$.
Apply item~1 of the induction conventions simultaneously to all
proper descendant subtrees of $F$. There are only finitely many,
so we can retain positive mass.

Let $L$ range over the $\ell$ remaining downward child subtrees
at $x$. Their first images are diffuse. We can include $L$ in
Lemma~\ref{lem:compare} or leave it out and use its own likelihood
bound afterwards. We consider omission only for $q=3$ and $h>0$.
In that case put
\begin{equation}\label{eq:price}
         a_L=\min\{\alpha,w(L)/h-\beta(L)\},
               \qquad A_*=\sum_L a_L.
\end{equation}
These prices are nonnegative by induction. Omit $L$ when the second
term is smaller. There are finitely many choices of the omitted set,
so we may fix it on a positive subevent.

Make a record $O_f$ by removing the labels of all selected subtrees $J_i$ from
$W$ and inserting their predicted first images. This describes the random
record with the \emph{actual} first images on our success event. In the
unrestricted law, use the actual images to define $O_f$ on all outcomes. To
get $O_r$ omit the chosen $W_L$, if any. On the event both records are
determined by $W$, so all required first images remain diffuse.
When the parent of $x$ belongs to $V$, its first ordinary label is
the $g$ of the upward branch. All other data on that side, including
the anchor if present there, give the remainder $o$ of
Section~\ref{sec:pair}. This remainder may be empty.

Apply Lemma~\ref{lem:compare} to $O_r$ with the $r$ physical labels
at $x$ and the optional anchor step as its $r_0=r+e$ direct steps
in $\Omega$. The $m$ further steps are precisely the selected images.
The range of $m$ in \eqref{eq:fork} is just what
\eqref{eq:comparison} requires.
If $x$ has a parent in $V$, we include the full upward record, up to
and including the anchor when present. Thus $k_u\le1-e$.
The direct values are distinct. Since $r_x<q$,
Lemma~\ref{lem:rank} gives $\Delta(X_x)\le\tau$. Section~\ref{sec:rank}
gives $\Delta(g)\le\tau$ for every first label, including the upward
one, and \eqref{eq:sort} on every retained downward branch.
See Figure~\ref{fig:fork} for the two roles of the parent.

Write $\sigma_f,\sigma_r$ for the unrestricted marginals of $O_f,O_r$.
At arbitrarily small loss we have
\[
            \sigma_f(O_f)
              \lesssim \sigma_r(O_r)\prod_{L\ \mathrm{omitted}}K_L(W_L\mid X).
\]
In fact the omitted records, given $X,O_r$, have the product law on the right
by tree independence. Write $D$ for the tuple of omitted records, $K^{\mathrm{om}}_u(d)$ for
this product at $X=u$ and $q_o(d)=\Pr(D=d\mid O_r=o)$. At the
actual sample,
\[
 \E\left[\frac{q_{O_r}(D)}{K^{\mathrm{om}}_X(D)}
               \,\middle|\,X=u,O_r=o\right]
       =\sum_{d:\,K^{\mathrm{om}}_u(d)>0}q_o(d)\le1 .
\]
The bound follows by Markov's inequality, including when some of the
product kernels vanish.

For each omitted subtree \eqref{eq:likelihood} now restores the
record with law $\sigma_L$ at cost at most $C\tau^{a_L}$, since
$p^{-w(L)}=\tau^{w(L)/h}$ and we may drop $M^{-1}$.
Combining with Lemma~\ref{lem:compare} gives
\begin{equation}\label{eq:reinsert}
             \sigma_f(O_f)\lesssim\tau^{\,P_*}\rho_f(O_f),
\qquad P_*=
\begin{cases}
 0 & h=0,\\
 \dfrac mt(1+\alpha\ell+2\gamma k_u)&h>0,\ q\ge4,\\
 m+A_*&h>0,\ q=3.
\end{cases}
\end{equation}
At $h=0$ we used $\tau=1$. For $q=3$ we have $m=t$ and
$1+2\gamma k_u\le m$.
The probability $\rho_f$ consists of separate stationary factors for
the $m$ selected images, the law $\mu$ from Lemma~\ref{lem:compare}
and the factors $\sigma_L$ for omitted branches. When $q=3$ and $m=1$,
the anchor has its own factor $\nu(c)$ and no other factor reads $c$.

\subsection{Recovering the selected images}

Let $G_0$ be the remaining positive success event. It retains the
failure condition for proper $F$ and distinctness of the direct
values. We have fixed the predicted set, the fork, the omitted
branches and whether $h=0$. In addition to the rank, sorting and
pendant tests we impose
the finitely many smaller-subtree bounds and reciprocal bounds
from item~1, the conclusion of Lemma~\ref{lem:compare}, the
Markov bound for the omitted records and \eqref{eq:first}
for the selected children. Each costs arbitrarily small fixed
loss. At any specified predictor input $W$ we have
\begin{equation}\label{eq:recover}
          \Pr(G_0,W)\le \sigma_f(O_f)
                              \prod_i L_{J_i}(W_{J_i}\mid Y_i).
\end{equation}
Indeed the predictors specify the first images $Y_i$, hence $O_f$. Before
restrictions the remaining labels in each selected subtree are generated given
just its first image. The right side of \eqref{eq:recover} is an unrestricted
marginal at the specified values. The argument requires no independence after
conditioning on success.

Pair each stationary $\nu(Y_i)$ of \eqref{eq:reinsert} with the corresponding
conditional law in \eqref{eq:recover} and apply \eqref{eq:first}. We obtain
\begin{equation}\label{eq:total}
 \Pr(G_0,W)\lesssim M^{-m}\rho_*(W)
             \tau^{\,P_*}\prod_i p^{1-w(J_i)}\tau^{-\beta(J_i)}.
\end{equation}

The probability $\rho_*$ uses $Q_{J_i}^*$ for each selected subtree
and the comparison factors in $\rho_f$ other than those for the $Y_i$.
It supplies all the predictor inputs. For $q=3,m=1$ it is $\nu(c)$
times a probability on the labels alone. The order of evaluation
matters. For every outcome $\omega\in G_0$, the left side of
\eqref{eq:total} is the mass of $G_0$ at $W(\omega)$. We first
apply \eqref{eq:recover} there, then estimate its right side
using $\tau$, $P_*$ and all $\beta(J_i)$ at this \emph{same}
outcome. We have not averaged a hidden threshold over possible
assignments.

If $h=0$, then $\tau=1$ and the factor after $\rho_*(W)$ in
\eqref{eq:total} is at most one by \eqref{eq:bal}. Summing over
the records occurring in $G_0$ gives $\Pr(G_0)=O(M^{-m})=o(1)$,
a contradiction. Take $h>0$ and put
\begin{equation}\label{eq:H}
       \delta_i=1-w(J_i),\qquad H_i=\beta(J_i)+\delta_i/h,\qquad
       R_*=P_*-\sum_i H_i.
\end{equation}
The extra factor in \eqref{eq:total} is $\tau^{R_*}$. On the
subevent $G'_0=G_0\cap\{R_*\le0\}$, bound $\Pr(G'_0,W)$ by
$\Pr(G_0,W)$, then sum over the records occurring in $G'_0$.
This gives $\Pr(G'_0)=O(M^{-m})=o(1)$. Thus we may assume $R_*>0$.

Section~\ref{sec:high} gives $R_*\le0$ for $q\ge4$.
For $q=3$, Section~\ref{sec:three} shows that a positive $R_*$
either leads to a contradiction after one change of the sampling law
or has $m=1$ and
\begin{equation}\label{eq:residual}
                         w(F)/h-R_*\ge K .
\end{equation}
In this last case $F$ is proper. Take for $G'_0$ the part of $G_0$
where $m=1$, $R_*>0$ and \eqref{eq:residual} holds. There
$\tau^{R_*}\le p^{-w(F)}\tau^{-\beta(F)}$. If $G'_0$ has positive
mass along a subsequence, apply item~3 to $G'_0$ itself. Compare
the label factor of $\rho_*$ with $\sigma_F$ by item~2 and use
$\Pr(G'_0,W)\le\Pr(G_0,W)$ in \eqref{eq:total}. Cancelling
$\nu(c)$ gives \eqref{eq:likelihood} on a positive subevent,
a contradiction. When $F=I$ we have $e=0$, so $m\ge2$ and this
last case cannot occur.

Both numerical arguments use the same integer. For each $J_i$
and each remaining downward branch $L$ at $x$,
\begin{equation}\label{eq:determinant}
                   \delta_i |L|+ w(L)|J_i|\ge1 .
\end{equation}
Indeed $w(U)=(1-\lambda)|U|+\sum_{v\in U}r_v$, so the possibly
nonintegral terms cancel. The integer is positive since
$\delta_i\ge0$ and $w(L)>0$.

\section{Densities at least four}\label{sec:high}

Here $q\ge4$ and $\beta=b$. By \eqref{eq:H} we need to show
$\sum_iH_i\ge P_*$.
The problem is that $P_*$ grows with the number of additional branches,
whereas \eqref{eq:bal} bounds only their total weight. We bridge
this gap using \eqref{eq:determinant}.
Put
\[
       a=2\gamma=\frac{2}{q-1},\qquad
       c_1=1-a\varepsilon,\qquad c_0=1-a .
\]

\subsection{How many labels contribute to a branch?}

Each downward side $L$ from $x$ starts in $B$. Every $A$ position in $L$ with
fewer than $q$ roots has at least one child in $B$, since it cannot be a
pendant. These children are distinct and none is the first position of $L$.
Hence
\begin{equation}\label{eq:position}
                         b(L)\ge c_1|L|+c_0+a w(L).
\end{equation}
Indeed, sum $2(q-r_z)-(q-1)(1-b_z)$ over $L$. Each $A$ position with $q$ roots
contributes zero and every other $A$ position contributes at least $-(q-3)$.
Each $B$ position contributes at least $q-3$, with the minimum at $r_z=2$. The
sum is at least $q-3$. Substituting the definitions gives \eqref{eq:position}.

\subsection{Comparing two branches}

For each $J_i$ and $L$ we have $w(L)/h\ge b(L)$. Use
\eqref{eq:position} twice and then \eqref{eq:determinant} to get
\[
\begin{aligned}
       w(L)(H_i-1)
        &\ge w(L)\big(c_1|J_i|-a\delta_i\big)+\delta_i b(L)\\
        &\ge c_1\big(w(L)|J_i|+\delta_i|L|\big)+c_0\delta_i\\
        &\ge c_1+c_0\delta_i .
\end{aligned}
\]
This is where a large diffuse branch can compensate for a small weight.

Let $S_0=\sum_i\delta_i$, $R=m^{-1}\sum_i H_i-1$ and $C_*=c_1+c_0 S_0/m$. Then
$R\ge C_*>0$, since \eqref{eq:position}, $|J_i|\ge1$ and $h\le1$ give
$H_i-1\ge c_1+c_0\delta_i$. The union of $x$ with all its downward branches is
connected. By \eqref{eq:bal} the total weight of the diffuse downward branches
is at most
\[
             B_* = t+1+e-\varepsilon-m+S_0 .
\]
Average over $i$ and sum over $L$ to obtain $\ell C_*\le B_* R$. This holds also when $\ell=0$.

\subsection{Paying for the comparison}

At a position with at least two exterior neighbours, $1+2\gamma k_u\le t$.
Indeed if $e=1$ there is no upward branch. If $e=0$ we have $t\ge m\ge2$. It
remains to show $\alpha \ell\le tR$. We have
\[
\begin{aligned}
      t C_*-\gamma B_*
        &=t(1-\gamma-2\gamma\varepsilon)-\gamma(1+e-\varepsilon-m)
                       +(t c_0/m-\gamma) S_0\\
        &\ge (q-3-\varepsilon)/(q-1).
\end{aligned}
\]
The last coefficient is nonnegative since $c_0\ge\gamma$ and $t\ge m$. The
part independent of $S_0$ is minimised at $t=m=e=1$. Except at
$q=4$, $\varepsilon=1$, the
lower bound is strictly positive. As $B_*\le q+1$, the choice of $\xi$ in
\eqref{eq:slope} gives $t C_*\ge\alpha B_*$. This proves $\alpha \ell\le tR$,
so $P_*\le m(1+R)=\sum_i H_i$ by \eqref{eq:reinsert}.

When $q=4$, $\varepsilon=1$, all downward weights are positive integers at
most one, so $\ell\le t+e-m\le t$. Each $J_i$ starts with weight at most $-1$
and contains at least two positions with $q$ roots. Thus $H_i\ge2$. Taking
$\xi=1/10$ gives $\alpha<1$, so $P_*\le(m/t)(t+\alpha t)\le2m$.
Again $R_*\le0$.

\section{Densities from three up to four}\label{sec:three}

Now $q=3$, $r=1$ and $m=2-e$. Write
\[
              s=\lambda-3,\quad z=s/h,\quad
              \alpha=3/5,\quad K=1+\alpha(1+z).
\]
We have $w_v=r_v-2-s$ at every position. In this range the
contribution per position in \eqref{eq:position} may be too small.
Instead we will charge each additional branch its individual
price from \eqref{eq:price}.

For a subtree $U$ write $N_1(U)$ for the number of positions with one root and put
\[
          d_U=s|U|+w(U)=b(U)-N_1(U).
\]
All $J_i,L$ are proper descendant subtrees of $F$. Thus $0<w(U)\le1$ and $d_U$
is a positive integer for each of them. Write
\[
      W_L^*=\frac{w(L)}h,\quad D_i=\frac{\delta_i}h,\quad
      r_i^*=\beta(J_i)-1,\quad u_i=H_i-1=r_i^*+D_i .
\]
In particular $W_L^*\ge \beta(L)+a_L\ge1+a_L$ and $0\le a_L\le\alpha$. A
branch is called capped when its $\beta$ equals $K$.

\subsection{Comparing a selected and an additional branch}

Multiply \eqref{eq:determinant} by $z=s/h$. The identity
$d_U=s|U|+w(U)$ gives
\[
              W_L^*(d_{J_i}-1)+D_i d_L\ge z.
\]
Consequently, if neither branch is capped,
\begin{equation}\label{eq:strong}
                 W_L^* u_i
                  \ge z+a_L D_i+W_L^* N_1(J_i).
\end{equation}
Here $W_L^*-d_L\ge a_L$. The term involving $N_1$ explains why it is useful to
count \emph{all} three-root positions before truncating the saving.

For all branches we get the weaker but useful inequality
\begin{equation}\label{eq:weak}
                         W_L^* u_i\ge a_L(z+D_i).
\end{equation}
For a capped $J_i$, use $r_i^*=\alpha(1+z)$ and $W_L^*\ge1+a_L$. For an
uncapped $J_i$ with $b(J_i)=1$, its $d_{J_i}$ is one. Thus $D_i=z|J_i|\ge2z$
since it starts with fewer than $q$ roots and contains a three-root position.
Again $W_L^*\ge1+a_L$ suffices. Otherwise $r_i^*\ge1$. If $L$ is capped,
$W_L^*\ge1+\alpha(1+z)+a_L$ suffices, and \eqref{eq:strong} settles the
remaining case.

\subsection{Two selected children}

When $m=2$, the weight of $x$ and all its downward branches is at most one.
Since $w_x=-1-s$, this gives
\[
                     \sum_L W_L^*\le z+D_1+D_2 .
\]
Sum \eqref{eq:weak} over both $i$ and all $L$. If $z+D_1+D_2>0$, then
\[
                A_*(2z+D_1+D_2)\le (u_1+u_2)(z+D_1+D_2),
\]
so $A_*\le u_1+u_2$. If $z+D_1+D_2=0$ there are no $L$ and the same conclusion
holds. This is $R_*\le0$.

\subsection{Changing a pair of labels}

It remains to handle $m=1$. Write $J$ for the unique selected
subtree. Now $x$ is the first position of a proper $F$. We first
dispose of the case $N_1(J)=0$, without comparing $b(J)$ with
the random level $K$. The first position $y$ of $J$ is in $B$
with two roots. Write $E_{\mathrm{old}}$ for the retained part
of $G_0$ with $R_*>0$ in this case. On this event the image $Y$
of $y$ is predicted from $W=(c,W_F)$, while $X$ and the first
images of all other child subtrees of $x$ are diffuse given $W$.

At the actual image $Y=X_y$, replace just the two ordinary labels
$f_y$ by a conditioned pair $f_y^+$, using a seed independent of
the entire old experiment $(X_I,f_I)$. Keep $f_y$ as a latent
variable and write $W^+$ for the new record. Every previously
diffuse position remains diffuse given $W^+$ on $E_{\mathrm{old}}$.
Indeed, on this event the old predictor gives $Y$, so we can
simulate $W^+$ from $W$ and a fresh seed. The old event does not
read this seed. A successful predictor after the change would
therefore give a randomised predictor before it, and hence a
deterministic one by averaging.

On this event $Y$ cannot be predicted from $W^+$ with positive success. If it
could, apply the comparison for one selected image of Section~\ref{sec:induct}
with the labels of $J$ omitted. The new denominator $D_2(Y)$ pays $S(Y)$, and
all subtrees \emph{below} $y$ have their original laws and the smaller-side
estimates. In particular this argument does not require \eqref{eq:likelihood}
at $J$ for the changed labels.

Impose distinctness again at $o(1)$ loss. On a positive subevent
$E^+\subseteq E_{\mathrm{old}}$ maximise the set of positions of
$F$ jointly predicted from $W^+$, allowing a further subsequence.
The walk and thus $\tau,h$ are unchanged, so $h>0$ and the rank
conditions persist. We retain the original tests and estimates
on unchanged branches, with the old labels still available as
latent data.

Apply registration to the new diffuse component containing $x$.
The unrestricted new labels are independently generated at their
own positions. All children of $x$ are diffuse, so only its anchor
is outside this component at $x$. A new fork $x'\ne x$ must have
at least two predicted children. Even if $x'$ lies in $J$, the
subtrees starting at its children have their original laws.
The one-child comparison of Section~\ref{sec:induct} and
\eqref{eq:pendant} again force $x'$ to be in $A$ with one root
and exactly two predicted children. Since $N_1(J)=0$, it follows
that $x'$ lies outside $J$.

Consequently the downward tests \eqref{eq:sort} and smaller-subtree
estimates at $x'$ are unchanged. The new pair occurs only in the
upward remainder $o$. Its first image $v$ still has its ordinary
first label, since $y$ is not adjacent to $x'$. Conditional on $v$,
the new unrestricted law $L_v^+$ of $o$ has exactly the independence
required in Section~\ref{sec:pair}. Thus Lemmas~\ref{lem:post}
and~\ref{lem:compare} apply on the coupled space, allowing $E^+$
to read $f_y$ as well. No new label needs to be sorted.

We can now repeat the argument from the choice of the fork through
\eqref{eq:total} with $W^+$, $e'=0$ and $m'=2$. The two-child
inequality just proved gives a contradiction. The change serves
only to rule out this case within $F$. All estimates passed to
larger subtrees concern the original law.

\subsection{The remaining one-child case}

Suppose $m=1$ and $N_1(J)\ge1$. Omit the index on $D_i,r_i^*,u_i$
and write $D,r^*,u$ respectively. We need only a pointwise
inequality on the event $R_*>0$, where $A_*>u$ and hence
$\ell>u/\alpha$. With $B_*=\sum_L(W_L^*-a_L)\ge\ell$ we have
\[
     w(F)/h=\sum_L W_L^*-z-D,\qquad
     w(F)/h-R_*=B_*+r^*-z .
\]
We therefore need
\begin{equation}\label{eq:final}
                              B_*+r^*\ge K+z.
\end{equation}
If $J$ is capped, $r^*=\alpha(1+z)$ and $\ell>1+z$. This proves \eqref{eq:final}.

If $J$ is uncapped, then $r^*=b(J)-1\ge1$. In fact $\ell\ge4$.
For $r^*\ge2$ this follows from $\ell>u/\alpha$. For $r^*=1$
we have $d_J=1$ and $2=b(J)<K$, so $z>2/3$ and
$D=z|J|\ge 2z$. Again $\ell>u/\alpha$ suffices.

For every uncapped $L$, \eqref{eq:strong} gives
\[
            u(W_L^*-a_L)\ge z+1-\alpha r^*.
\]
For a capped $L$ we have $W_L^*-a_L\ge K$. Therefore
\[
           B_*\ge\ell\min\left(K,\frac{z+1-\alpha r^*}{u}\right).
\]
The first alternative suffices since $2K\ge z$. In the second,
$r^*<\alpha(1+z)$ makes the numerator positive. Therefore
$\ell>u/\alpha$ gives $B_*+r^*\ge(1+z)/\alpha$. Finally
\[
                 (1+z)/\alpha\ge(1+\alpha)(1+z)=K+z
\]
since $\alpha=3/5$. This proves \eqref{eq:final}, hence \eqref{eq:residual}.

This completes the induction. On the whole tree the first position
is either predictable, which \eqref{eq:first} excludes, or its diffuse
component has a fork with at least two selected children. Substitution
in \eqref{eq:total} gives a contradiction by Section~\ref{sec:high}
for $q\ge4$ and by the two-child argument above for $q=3$.
This proves Lemma~\ref{lem:bound} and Theorem~\ref{thm:max}
for $\lambda\ge2$.\hfill$\square$

\appendix
\section{Densities below two}\label{app:low}

Here $1<\lambda<2$. Every $r_v$ is one, by \eqref{eq:bal}, and
$(2-\lambda)|I|\le1$. The advantage is that
\begin{equation}\label{eq:subsets}
                2|D|-1\le\lambda|D|
                  \qquad(\varnothing\ne D\subseteq I)
\end{equation}
even when $D$ is disconnected. We can use a single counting bound
for all the positions that are still predictable. We adapt the
successive resampling of \cite[Sections~3--4]{LD}. Each component
already made diffuse supplies one new label, drawn from a conditional
law so that a boundary probability cancels.

Use the minimal counterexample and the walk from
Section~\ref{sec:setup}, with $H=G$. Call positions in $D$ pending
and the components of $I\setminus D$ old. In the unrestricted law,
conditional on the walk $X$, old components draw their labels $f_U$
independently, each using only $X_U$ and private randomness.
Each label at $u$ is adjacent to $X_u$. We may use an auxiliary coin
to realise a restricted event on this space. Pending positions have
no labels yet. Put
\[
                     L=(X_D,(f_U)_U).
\]
On a positive event $E$ the walk images and labels must be distinct,
and each old position must be diffuse given $L$ on $E$.
Initially $D=I$ and $E$ is injectivity of the walk.

If $D$ is empty, apply Section~\ref{sec:predict} to $U=I$ with no
exterior values to obtain the forbidden packing.
Otherwise each old component $U$ has at least two boundary edges by
the same argument. Indeed its local record is a function of $L$.
Let $\partial U$ denote the positions in $D$ adjacent to $U$.
No such position is met twice from $U$.

Let $c$ and $s$ count the pending and old components, respectively.
Contracting them gives a tree with $c+s-1$ edges. Orient it away
from any pending component. Every old component $U$ then has a
pending child since it has at least two boundary edges.
Choose one and write $uy$ for the corresponding
edge, $u\in U$. The positions $y$ are distinct because the chosen
children have unique parents.

\subsection*{Drawing a label at the chosen child}

Write $f=f_U$ and $b=X_y$. Given $f,b$, use the subprobability
\[
                 Q_U(a\mid f,b)=\Pr(E,X_u=a\mid f,b)
\]
to draw a label $a$ at $y$. Mark this draw as successful. On the
remaining mass draw an ordinary label and mark failure. Set $Q_U=0$ off the support of $(f,b)$. This is a
fixed kernel of $f,b$ computed in the preceding experiment. In
particular it does not read any other realised variable. Set
$\pi_f(a)=\Pr(X_u=a\mid f)$ and $\sigma_f(b)=\Pr(X_y=b\mid f)$.
The boundary step is fresh, so
\begin{equation}\label{eq:trial}
          \sigma_f(b)Q_U(a\mid f,b)\le\pi_f(a)P(a,b).
\end{equation}
This also verifies adjacency. Give the other pending positions
ordinary labels. Use mutually independent fresh seeds, independent
also of the entire preceding experiment.

All trials succeed together on a positive part of $E$. Indeed
their individual success probabilities are $\Pr(E\mid f,b)$.
Each falls below $\eta$ on at most $\eta$ of $E$-mass. Choose $\eta$
small and use independence of the seeds. Moreover,
$\E\max_a Q_U(a\mid f,b)=o(1)$ by diffuseness of $X_u$ given $L$.
Conditional on the old experiment and the other seeds, the probability
that a successful trial hits a specified old or new image is at most
this maximum before averaging. For ordinary labels use $O(1/d)$.
Thus we retain a positive event $A\subseteq E$ with all successes
and distinct images. Let $W$ be the complete label record.

\subsection*{Why the pending set decreases}
We claim that $X_D$ cannot be jointly predicted from $W$ on
positive $A$-mass. For a pending component $C$, let $F_C$
be its stationary tree-walk mass. For an old component $U$, let
$\mu_U$ be the marginal law of $f_U$, let
$j_U=|\partial U|$, and put
$\Theta_U(b_{\partial U}\mid f_U)=
\Pr(X_{\partial U}=b_{\partial U}\mid f_U)$.
Factor the walk across its cut edges. For $x_D$ in the prescribed
classes and all $\mu_U(f_U)>0$ the exact mass of $L$ is
\begin{equation}\label{eq:forest}
 \Pr(L=(x_D,(f_U)_U))
 =\prod_C F_C(x_C)
   \prod_U
   \frac{\mu_U(f_U)\Theta_U(x_{\partial U}\mid f_U)}
        {\prod_{v\in\partial U}\nu(x_v)}.
\end{equation}
This follows by multiplying the walk laws on the components and
one symmetric factor $P(x,z)/\nu(z)$ per cut edge, then summing
the old interiors. Repeated boundary vertices in different
components cause no change to the identity.

Expose the boundary outwards from $U$, keeping its chosen
neighbour $y$ first. Given the old interior and its labels, the boundary
steps are independent. After averaging over this interior, each further
specified step, even given the preceding steps, still has mass at most
$C/d$. Thus
$\Theta_U\le \sigma_{f_U}(x_y)(C/d)^{j_U-1}$.
Multiplication by \eqref{eq:trial} cancels $\sigma_{f_U}(x_y)$.
The factor for $U$ in \eqref{eq:forest}, including its successful trial, is
therefore at most
\[
                    C p^{-j_U}\mu_U(f_U)\pi_{f_U}(a).
\]
Let $\mathcal Q$ first draw the old records independently with
laws $\mu_U$, then the selected roots with laws $\pi_{f_U}$,
and the other pending roots with stationary laws.
This is a probability law on $W$, independent of $x_D$.
The pending walk masses cost at most
$C n^{-|D|}p^{-(|D|-c)}$. The $|D|-s$ ordinary root draws
cost at most $Cp^{-(|D|-s)}$.
Since $\sum_Uj_U=c+s-1$, we obtain by \eqref{eq:subsets}
\begin{equation}\label{eq:pending}
 \Pr(A,X_D=x_D,W=w)
 \le
 \frac{C\mathcal Q(w)}
      {n^{|D|}p^{\,2|D|-1}}
 \le C M^{-|D|}\mathcal Q(w).
\end{equation}
The same calculation covers $D=I$, when there are no old components.
Summing \eqref{eq:pending} over any proposed assignment $x_D=g(w)$ proves the claim.

No old coordinate becomes predictable either.
The newly generated roots and flags are a random function of $L$
using independent seeds. Thus a prediction from $W$, restricted
to $A\subseteq E$, would give a randomised prediction from $L$
on $E$, contradicting diffuseness.

Choose, allowing further subsequences, a largest set $D'$ jointly
predicted from $W$ on positive $A$-mass. Restrict to the successful
predictions to obtain an event $E'$ of positive
probability. The preceding two paragraphs give $D'\subsetneq D$.
Maximality gives diffuseness of every coordinate outside $D'$
on $E'$ given $W$. On $E'$,
\[
             L'=(X_{D'},W_{I\setminus D'})
\]
is a function of $W$, so the same diffuseness holds given $L'$.

Forget the trials at $D'$ and all flags, keeping the unrestricted
marginal of $X,W_{I\setminus D'}$.
Its root blocks are local on the new components of $I\setminus D'$.
Indeed a retained selected trial at $y$ reads only $X_y$ and
the roots of its supplying old neighbour $U$. Both lie in the
same new component. The complete trial law, including its failure
part, is retained. Independent blocks in different new components
therefore remain independent given the walk.

Finally transfer $E'$ as a subprobability to this unchanged
marginal, or realise its conditional probability by an auxiliary
coin. This preserves its mass, distinctness, and all conditional
event atoms given $L'$. It gives the required diffuseness for the next stage,
without conditioning or changing the unrestricted local root law.
Each stage strictly decreases $D$, so the iteration reaches
$D=\varnothing$, giving the contradiction already noted.
All draws and realisations respect the prescribed classes.
This proves Theorem~\ref{thm:max} in the last range and hence
Theorem~\ref{thm:one}.\hfill$\square$

\section*{Acknowledgement}
AI assisted with the research, literature searches, exposition and
verification. The proofs are mathematical and have not been formally
verified.

\end{document}